\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.65cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={When projection flattening lifts to paraboloids},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Fourier flattening, affine non-concentration, paraboloid, finite type}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Projection flattening and paraboloids]{When projection flattening lifts to paraboloids}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Rea}{\operatorname{Re}}

\begin{document}
\begin{abstract}
We prove that uniform affine non-concentration of a base probability implies Fourier flattening of its paraboloid lift without compact support, and extend the conclusion to finite-type maps and uniform finite-type graphs. For every $0<\alpha<d/2$ we construct compactly supported base probabilities with Fourier decay of order $\alpha$ whose lifts fail every finite flattening moment. A projection second-moment hypothesis yields the sharp universal fixed output exponent $2+4/d$.
\end{abstract}
\maketitle

\section{Introduction and results}
Use $\widehat\nu(\xi)=\int e^{-2\pi i x\cdot\xi}d\nu(x)$
for finite measures in their ambient Euclidean space.
For a probability $\nu$ define its flattening property
to mean
\begin{equation}\label{eq:flatten}
 \text{for every }\epsilon>0\text{ there is }1\le p<\infty
 \text{ with }\int_{B_R}|\widehat\nu|^p\le C_{\epsilon,\nu}R^\epsilon
                                      \quad(R\ge1),
\end{equation}
where balls are centered at zero and integrals
have the ambient Lebesgue measure. Since the
transform is bounded by one, increasing $p$
preserves each such estimate.

In the work on uniformly perfect measures on
strictly convex planar graphs, Algom and Orponen
\cite[Section 1.1, p.~4]{AO} asked whether a probability
on a paraboloid is flattening if its projection
onto the base is uniformly affinely non-concentrated
in Khalil's sense; they also raised the more
general possibility that flattening itself
suffices for the projection. Their earlier
discussion attributes the self-similar parameter
case on nondegenerate curves to Algom and
Khalil~\cite{AK}. The ambient-space
affine-non-concentration theorem is due to
Khalil~\cite[Corollary 1.8, Remark 1.9,
Corollary 11.4 and Remark 11.5]{K}; we use this
theorem as an external input and do not reprove
its additive-combinatorial step. A graph itself
need not satisfy that input because of its
tangent hyperplanes.

\subsection{The two projection questions and the endpoint}
The questions are explicit in \cite[Section~1.1]{AO} (v2), where the weaker possibility assuming only Fourier flattening of the projection is also raised. Khalil's ambient flattening theorem \cite{K} and Algom--Khalil's self-similar parameter theorem \cite{AK} are prior inputs and related results, respectively. Our new scope is to pass from uniform affine non-concentration on the base to flattening on the paraboloid without a support radius restriction, by forming transverse groups and applying the ambient theorem to the resulting measures. It is essential that the grouped perturbations, not the original graph measure, satisfy the geometric hypothesis. In the opposite direction, a single compactly supported projection with any prescribed decay exponent less than \(d/2\) produces power growth of every finite Fourier moment on the paraboloid, not merely a failure at some predetermined exponent. The separate second-moment criterion determines the universal fixed output exponent \(2+4/d\), with examples ruling out every smaller exponent. The further finite-type results distinguish uniform control on unbounded graphs from mere pointwise curvature. These assertions do not claim priority for the underlying ambient theorem or earlier self-similar case.

Let $W(w)$ denote the open distance-$w$
neighborhood of an affine hyperplane $W$.
A probability $\mu$ on $\R^d$ satisfies the
enlarged-ball affine-non-concentration condition
if for some $c\ge1$, $0<r_0\le1$, and
nondecreasing modulus $\varphi(t)\to0$
as $t\downarrow0$,
\begin{equation}\label{eq:ANC}
 \mu(B(x,r)\cap W(tr))\le\varphi(t)\mu(B(x,cr)),
 \quad x\in\operatorname{supp}\mu,\quad
                  0<r\le r_0,\quad 0<t<1 .
\end{equation}
The usual symmetric-radius condition is the case
$c=1$. Balls may be fixed consistently open or
closed (slightly enlarged radii handle boundary
issues when using coverings).

\begin{theorem}\label{thm:main}
Let $d\ge1$, $\mu$ a Borel probability on $\R^d$,
and $\sigma=(x,|x|^2)_*\mu$ its paraboloid lift.
\begin{enumerate}
\item If $\mu$ satisfies~\eqref{eq:ANC}, then
$\sigma$ satisfies~\eqref{eq:flatten}, whether or
not $\mu$ is compactly supported.
\item For every $0<\alpha<d/2$ there exists a
compactly supported probability $\mu$ with
$|\widehat\mu(\xi)|\lesssim(1+|\xi|)^{-\alpha}$,
but for its lift
\[
 \limsup_{R\to\infty}
       \frac{\log\int_{B_R}|\widehat\sigma|^p}{\log R}
                            \ge\min(d/2-\alpha,1)
                         \qquad(0<p<\infty).
\]
The same probability works for all finite $p$.
In particular its projection may have
$\widehat\mu\in L^{p_0}(\R^d)$ for any
prescribed $p_0>2$, while its lift fails
flattening.
\item If for every $\eta>0$,
$\int_{B_T}|\widehat\mu|^2\lesssim_\eta T^\eta$
for $T\ge1$, then~\eqref{eq:flatten} holds for
$\sigma$ with the fixed exponent $q=2+4/d$.
No smaller fixed exponent is universally
sufficient even for compactly supported
input with an $L^2$ density.
\end{enumerate}
\end{theorem}
The last two assertions distinguish the
hypothesis on a single projection moment
from its optimal universal output exponent.
They do not characterize every individual
projection whose lift is flattening.
We also prove a finite-type map criterion
(in any codimension), and show that on
unbounded graphs pointwise positive curvature
alone is not sufficient without its uniform
control. No priority claim beyond the cited
scope is made.

\section{Local affine non-concentration and its perturbations}
\subsection{A one-scale contraction}
\begin{lemma}[Local perturbation estimate]\label{lem:contract}
We establish a power bound from the arbitrary
modulus in~\eqref{eq:ANC}. There are $\lambda>0$
and $\rho>0$, depending only on $d,c,\varphi$,
such that for $H(x)=e\cdot x+b+E(x)$
with $|e|=1$ and $\operatorname{Lip}(E)\le\lambda$,
any center $z$ satisfies
\begin{equation}\label{eq:small}
 \mu(B(z,r)\cap\{|H|\le tr\})
                   \le Ct^\rho\mu(B(z,2r)),
                      \quad 0<r\le r_0,\ 0<t<1 .
\end{equation}
The perturbation may be defined only on a
convex ball containing the points to be
tested: composition with the nearest-point
projection onto its closure preserves the
Lipschitz constant and extends it.

\end{lemma}
\begin{proof}
Let $0<w\le r$,
and cover $\operatorname{supp}\mu\cap B(z,s)\cap\{|H|\le\tau w\}$ (if empty its mass is zero) by balls of radius $w$
with centers an extremal $w/2$-separated
family in the tested set. Such a family
exists by greedy packing, is finite for
bounded $s$, and the enlarged balls of
radius $cw$ have overlap at most a
constant $N(d,c)$ by volume comparison
of disjoint $w/4$ balls. For a point $y$
of the tested set in a covering ball
with center $x$, the relation
$|H(y)-H(x)|\le2\tau w$ implies
$|e\cdot(y-x)|\le(2\tau+\lambda)w$.
Choose $0<\tau<1/4$ with $N\varphi(4\tau)\le1/2$ and $0<\lambda\le\tau$. The tested points lie strictly in the width-$4\tau w$ slab, since $2\tau+\lambda\le3\tau<4\tau$; this makes the argument valid with open balls and slabs as well.
Using~\eqref{eq:ANC} at each support
center, every larger ball lies in
$B(z,s+cw)$ and, since $\operatorname{Lip}(H)
\le1+\lambda$, in $\{|H|\le K w\}$
for $K=3c+2$ because $\tau+(1+\lambda)c<1/4+5c/4<K$. The overlap estimate
gives
\[
 \mu(B(z,s)\cap\{|H|\le\tau w\})
 \le\tfrac12\mu(B(z,s+cw)\cap\{|H|\le Kw\}).
\]
Put $\rho=\log2/\log(K/\tau)$ and set $w_0=tr/\tau$, $w_{j+1}=(K/\tau)w_j$,
and start with $s=r$. Apply the contraction
until the next scale exceeds $r/(4c)$.
The radii added have geometric sum at
most $r$; all chosen $w_j\le r_0$.
The number of steps is
$\log(1/t)/\log(K/\tau)+O_{c,\tau}(1)$,
with zero steps if the initial scale is
already too large. In that case $t>\tau/(4c)$ and monotonicity bounds the tested mass by $(4c/\tau)^\rho t^\rho\mu(B(z,2r))$. If at least one scale is used, the sum of added radii is bounded by $c (r/(4c))/(1-\tau/K)<r$. The repeated factors
$1/2$ give~\eqref{eq:small} adjusting
the constant in the bounded $t$ case.
The proof used no polynomial assumption
on the original modulus.
\end{proof}

\subsection{Small values of finite-order functions}
Let $S$ be a bounded subset of the support,
and let $h$ be $C^l$ on a fixed neighborhood
of $S$ with all derivatives up to order
$l$ (other than the value, for which no
bound is needed) bounded and the top
derivatives sharing a modulus of continuity.
Suppose on $S$ there is a fixed multi-index
$|\omega|=l\ge1$ with
$|\partial^\omega h|\ge m>0$.
Then uniformly in $b\in\R$,
\begin{equation}\label{eq:finite}
 \mu(S\cap\{|h-b|\le v\})\le C v^{a_l},
          \quad 0<v<1,\qquad a_l=\rho\,4^{1-l}.
\end{equation}
Here $C$ may depend also on the size of
$S$, width of its neighborhood and the
specified derivative data, and not on $b$.
If the derivative indicator varies among
a finite collection, split into those sets.
An additional zero-order lower bound
on $|h-b|$ excludes the set altogether
for sufficiently small $v$.

For $l=1$, cover $S$ by a bounded number
of balls of a fixed sufficiently small
radius $r$ with centers in $S$, using
packing. At each center the gradient
norm is at least $m$. On its ball the
variation of the gradient is smaller
than $\lambda$ times the center norm,
by the common modulus and the choice
of $r$. Divide $h-b$ by that norm,
subtract its affine tangent, and
apply~\eqref{eq:small}; for the small
relative thickness $v/(r|\nabla h|)$
the resulting bound is $Cv^\rho$,
and for larger thickness monotonicity and mass at most one give the claimed bound upon increasing the constant.
For $l\ge2$ choose $i$ with $\omega_i>0$.
The set $|\nabla h|\le v^{1/4}$ is
contained in $|\partial_i h|\le v^{1/4}$,
so induction at order $l-1$ bounds its
mass by $C v^{a_{l-1}/4}$ on $S$.
For the rest take covering balls of
radius $r=c_1 v^{1/4}$ centered at such
points, where $c_1$ is fixed small
enough to be within the domain and $r_0$.
Their gradient norms $G>v^{1/4}$,
and the bounded second derivatives
ensure that after division by $G$
the Taylor linear perturbation has
Lipschitz constant at most $\lambda$:
$C r/G\le C c_1$. Thus the relative
thickness is $v/(G r)\le C v^{1/2}$.
By~\eqref{eq:small} the mass on each
ball is bounded by $C v^{\rho/2}$ times
its doubled-ball mass. The doubled
balls have bounded overlap, so summing
costs no power of the number of centers.
Combining both parts proves~\eqref{eq:finite}.
The exponent is independent of derivative
constants, which affect only the multiplier.

\subsection{Independent blocks after row normalization}
Let $P=[P_1\ \cdots\ P_b]$ be an
$n$ by $bd$ real matrix with
$PP^{\mathsf T}=I_n$, and $\mu_i$ be
probabilities satisfying~\eqref{eq:ANC}
with common parameters.
If $E_i:\R^d\to\R^n$ have
$\operatorname{Lip}(E_i)\le\lambda/(2\sqrt b)$,
then the image $\omega$ under
\[
 H(x_1,\ldots,x_b)=\sum_{i=1}^b(P_i x_i+E_i(x_i))
\]
of the product measure satisfies a common
enlarged-ball condition with modulus
$C t^\rho$ and fixed enlarged-ball
factor. In fact, given a unit output
normal $\theta$, choose $i$ with
$|P_i^{\mathsf T}\theta|\ge b^{-1/2}$
since the sum of the squared norms is one.
Choose this block solely from $P$ and $\theta$, before fixing any of the other variables. Since $\sum_iP_iP_i^{\mathsf T}=I_n$, each block has operator norm at most one. Fixing all other variables, divide the
signed output distance to the hyperplane
by this norm. It then has linear part
a unit normal and perturbation
Lipschitz at most $\lambda/2$, hence
satisfies~\eqref{eq:small}. On the
preimage in this slice of a ball
$B(y,r)$ use a maximal $r/2$-separated
family of support centers and cover
by radius-$r$ balls. The preimage can
be unbounded; such a packing can be
chosen countably and has bounded
overlap of doubled balls by Euclidean
packing. On each, the tested
thickness divided by the normal norm
is at most $\sqrt b\,tr$; if that is
at least $r$, use the mass of the doubled ball and $1\le (\sqrt b\,t)^\rho$.
Every point in a doubled ball
has output in $B(y,6r)$ since the
single-block map has Lipschitz constant
at most two ($\|P_i\|\le1$).
Summing the bounds and integrating
the other variables proves
$\omega(B(y,r)\cap W(tr))\le
C t^\rho\omega(B(y,6r))$,
even for arbitrary $y$.
There was no injectivity assumption
on a single block. If the inputs
are compact and have bounded common
diameters, so does the output,
independently of the offsets of the
$E_i$ (the diameter only depends on
their Lipschitz bounds).

\section{Convolution grouping and the external theorem}
We record the mechanism for converting
the preceding non-concentration into
flattening after finitely many independent
sums. The external ambient theorem
\cite[Corollary 11.4 and Remark 11.5]{K},
with the identity projection in
Euclidean space, gives the following
uniform consequence. A compactly
supported family with bounded support
diameters and common~\eqref{eq:ANC}
has, for every $\eta>0$, an integer
$h=h(\eta)$ such that
\begin{equation}\label{eq:ambient}
 \int_{B_R}|\widehat\nu|^{2h}
                               \le C_\eta R^\eta\quad(R\ge1)
\end{equation}
for every family member $\nu$. Indeed
the exceptional set where
$|\widehat\nu|\ge R^{-\delta}$ has
volume $O_\eta(R^\eta)$ for $\delta=\delta(\eta)>0$, uniform across the family and depending only on the ambient dimension, loss and shared non-concentration parameters, since it is coverable by that many unit balls. On its complement
the $2h$th integral is $O(R^{n-2h\delta})$
in dimension $n$; choose $2h\delta\ge n$.
Support translations do not affect the Fourier modulus. For $r_0<1$ dilate by $1/r_0$, increasing a common support diameter $D_0$ to $D_0/r_0$. Definition 11.1 is met with an empty exceptional point set and all sufficiently fine scales good. Remark 11.5(2) allows fixed nested balls enclosing that dilated support, and the covering constant in Corollary 11.4 depends on the support diameter, not its threshold exponent. The change back in frequency has fixed Jacobian $r_0^{-n}$ and radius $r_0R$. Remark 11.5(1) explicitly permits the enlarged right ball, important because we have not assumed doubling.

For positive measures in $\R^n$ use a
fixed real nonnegative smooth compact
weight $\Phi$ with $\Phi\ge1$ on $B_1$
and nonnegative inverse Fourier transform.
For example, suitably rescale a bump
convolution with its reflection.
Define
$N_R(\lambda)^2=\int\Phi(\xi/R)
|\widehat\lambda(\xi)|^2d\xi$.
It is the norm of a weighted transform
and satisfies the triangle inequality.
The positivity of its inverse kernel gives
\begin{equation}\label{eq:dom}
    0\le\lambda\le\nu\implies N_R(\lambda)\le N_R(\nu),
      \qquad N_R(\lambda*\beta)\le\|\beta\|N_R(\lambda).
\end{equation}
For the first inequality expand the
square as the double integral of
$R^n\check\Phi(R(x-y))\ge0$; for
the second use the Fourier product
and the mass bound. This is an
integral domination statement, not
a pointwise comparison of transforms.

\begin{proposition}[Grouped convolution principle]\label{prop:grouping}
Suppose $\sigma$ is a probability and
for all sufficiently small $0<u<1$,
\[
 \begin{gathered}
 \sigma^{*b}=G_u+E_u,\quad \|E_u\|\le C u^a,\\
 G_u\le\sum_\alpha c_\alpha(\mathcal A_\alpha)_*\nu_\alpha,
 \quad \sum_\alpha c_\alpha\le C u^{-B},\\
 \mathcal A_\alpha(x)=v_\alpha+A_\alpha x,\quad
             \|A_\alpha\|\le C,\quad |\det A_\alpha|\ge c u^D .
 \end{gathered}
\]
All measures and coefficients here are
nonnegative, $a>0$, $B,D\ge0$, and the
probabilities $\nu_\alpha$ satisfy
\eqref{eq:ambient} uniformly even as
$u$ varies. Then $\sigma$ is flattening.
Explicitly for $0<\epsilon<1$ take
\[
 h=h(\epsilon/2),\quad
 \kappa=\frac{\epsilon}{2(1+2Bh+D)},\quad
 M=h+\left\lceil\frac{n}{2a\kappa}\right\rceil,\quad p=2bM .
\]
\end{proposition}
\begin{proof}
For $u=R^{-\kappa}$ expand $M$ independent
convolution factors $G_u+E_u$.
The terms with at least $h$ good factors
are dominated by
$\binom Mh G_u^{*h}*(\sigma^{*b})^{*(M-h)}$
by selecting $h$ of them and restoring
the remaining factors to the full measure.
The other terms have mass at most
$C_M u^{a(M-h+1)}$, giving at most
$C_M R^{n/2}u^{a(M-h+1)}\lesssim1$
in $N_R$. For $h$ of the affine images
in the good part, Hölder with exponent
$h$ on each transform power and a
change of variable give
\[
 \begin{split}
 N_R\big(*_{i=1}^h(\mathcal A_i)_*\nu_i\big)^2
 &\lesssim\prod_{i=1}^h
       \left(\int_{B_{C R}}
                   |\widehat\nu_i(A_i^{\mathsf T}\xi)|^{2h}
                                     d\xi\right)^{1/h}\\
 &\lesssim u^{-D} R^{\epsilon/2}.
 \end{split}
\]
Translations disappear in modulus,
the image ball fits a fixed multiple
of $B_R$, and the Jacobian cost is
$u^{-D}$. Use~\eqref{eq:dom} and
sum the good coefficients in the norm
before squaring, obtaining
$N_R(\sigma^{*bM})^2\lesssim
1+u^{-2Bh-D}R^{\epsilon/2}\lesssim R^\epsilon$.
On $B_R$ this is the desired integral
of $|\widehat\sigma|^{2bM}$.
Initial bounded scales can be absorbed
in the constant. The exponent $p$
does not depend on the multiplicative
constants in the assumed estimates.
\end{proof}

\section{Finite-type maps in any codimension}
\begin{theorem}\label{thm:map}
Suppose $\mu$ is compactly supported and satisfies
\eqref{eq:ANC}, and $F:\R^d\to\R^n$ is $C^k$,
$k\ge2$, on a neighborhood of its support.
Suppose at every support point,
\begin{equation}\label{eq:span}
 \operatorname{span}\{\partial^\alpha F(x):
                            1\le|\alpha|\le k\}=\R^n.
\end{equation}
Then $F_*\mu$ is flattening. The exponent for each
loss can be chosen in terms of $d,n,k$ and the
non-concentration parameters alone. Multiplicative
constants may additionally depend on support
diameter, neighborhood width, the derivative
bounds and moduli, a uniform spanning lower
bound in~\eqref{eq:span}, and image diameter.
\end{theorem}

\subsection{The bad group has power-small mass}
Let $a_*=\rho\,4^{2-k}$, with $\rho$ from
\eqref{eq:small}. At each support point $x$
and unit normal $\theta$,
\eqref{eq:span} implies that some scalar
$h_i=\theta\cdot\partial_i F$ has some
derivative of order $0$ through $k-1$
bounded below in modulus by $m>0$.
The bound $m$ can be uniform in $x,\theta$:
the maximum over the finite list of
absolute derivatives is a continuous
positive function on their compact product.
Derivative bounds and continuity moduli
for the corresponding scalar combinations
are uniform in $\theta$. On the set where
such a derivative of positive order is
bounded below, apply~\eqref{eq:finite}
with $b=0$; for order zero the event
$|h_i|\le v$ is empty for $v<m$.
Taking a finite union gives
\begin{equation}\label{eq:DF}
 \sup_{|\theta|=1}
 \mu\{x:|DF(x)^{\mathsf T}\theta|\le v\}
                         \le C v^{a_*},\qquad 0<v<1.
\end{equation}

For $b=n$ independent samples write the
$n$ by $bd$ matrix
$A(\mathbf x)=[DF(x_1)\ \cdots\ DF(x_b)]$.
Choose one column from each block sequentially:
given the previous independent choices, choose
a unit normal to their span and select the
column of the new block with maximal absolute
projection onto that normal. This is measurable,
for instance by projecting the first standard
basis vector with nonzero projection and
using fixed tie-breaking in the finite column
list; once failure occurs we stop. Conditional
on the previous choices, the probability
the largest new projection is smaller than
$u^{1/n}$ is at most
$C(\sqrt d\,u^{1/n})^{a_*}$
by~\eqref{eq:DF}, since all $d$ components
of $DF^{\mathsf T}\theta$ would then be
small. If every step succeeds, the volume
of the chosen $n$-column parallelepiped
is at least $u$ by Gram--Schmidt:
each successive orthogonal height is
at least the chosen projection.
The first-failure events are disjoint; integrating the conditional bound by product Fubini and summing over the $n$ possible indices gives $nC(\sqrt d\,u^{1/n})^{a_*}$. Cauchy--Binet, the sum of the squares of all full-row minors, then yields
\begin{equation}\label{eq:det}
 \mu^{\otimes b}\{\det(AA^{\mathsf T})^{1/2}<u\}
                            \le C u^{a_*/n}.
\end{equation}

For a scalar graph $F(x)=(x,g(x))$,
condition~\eqref{eq:span} is equivalent to
at least one nonzero scalar derivative
of $g$ of order two through $k$ at each
support point: the $d$ first derivatives
span the tangent space, and a nonzero
higher derivative has only the vertical
component and completes the span.
Only $b=2$ samples are needed in this case,
since the first and second differential
blocks have the same identity base,
and any minor containing the entire first
block and one column from the second
has absolute value equal to the corresponding
component of $\nabla g(y)-\nabla g(x)$. Indeed subtracting column $j$ of the first block from column $j$ of the second leaves the vertical difference. Hence Cauchy--Binet gives
\[
 \det(AA^{\mathsf T})^{1/2}\ge \max_j |\partial_jg(y)-\partial_jg(x)|
 \ge d^{-1/2}|\nabla g(y)-\nabla g(x)|.
\]
Fixing $x$ and applying~\eqref{eq:finite}
at the finite list of scalar functions
$\partial_i g(y)-\partial_i g(x)$ on
sets where the appropriate positive-order
derivative is bounded below, gives a
bad mass bounded by $C u^{a_*}$ instead
of the exponent in~\eqref{eq:det}.
On the paraboloid the exceptional
condition reduces directly to
$|x-y|\lesssim u$.

\subsection{Normalization of good groups}
Let $b$ be the number of samples and $a>0$
the bad-mass exponent from the preceding
estimates. Restrict to the good set where
$\det(AA^{\mathsf T})^{1/2}\ge u$.
Partition each input into half-open cubes
of side $c_0 u$ and pick one good
representative $\mathbf x^0$ in every
product box meeting the good support.
The number of boxes is $O(u^{-bd})$
by compact support. All matrices in
this paragraph are taken at the representative.
Set $L=(AA^{\mathsf T})^{1/2}$,
$P=L^{-1}A$. Then
$\det L\ge u$, $\|L\|\lesssim1$,
$\|L^{-1}\|\lesssim u^{-1}$ by the
product of singular values and their
upper bounds, and $PP^{\mathsf T}=I_n$.
On each coordinate cube define
\[
 E_i(x)=L^{-1}(F(x)-F(x_i^0)
                              -DF(x_i^0)(x-x_i^0)).
\]
For $u$ sufficiently small the closed
cube lies within the given neighborhood.
Its Lipschitz constant is bounded by
$C c_0$ using the second derivative
bound, since $DF$ varies by $O(c_0u)$
there. Choose $c_0$ sufficiently small
to obtain $\lambda/(2\sqrt b)$ as in
Section 2. Extend $E_i$ to all space
by composition with the nearest-point
projection to the closed cube.
On the product box the sum of the true
images equals $v+LH(\mathbf x)$ with
$H=\sum_i(P_i x_i+E_i(x_i))$ and
$v=\sum_iF(x_i^0)-A\mathbf x^0$.
The restricted good sum measure in
this box is positively dominated
by the whole probability
$(v+L\,\cdot)_*\omega$ where
$\omega=H_*(\mu^{\otimes b})$.
Indeed the two maps agree on the box,
and its good part is a restriction
of the product input. The whole
probability $\omega$ satisfies uniform
\eqref{eq:ANC} by the independent-block
lemma and has uniformly bounded
support diameter. Consequently
the ambient theorem gives~\eqref{eq:ambient}
uniformly in every chosen box and $u$.
The grouping result of Section 3
now applies with $B=bd$, $D=1$,
and the specified $a$. The bound on
the exponent depends on $a$ and the
dimension and non-concentration data,
not the differential constants; the
latter determine only $c_0$, the
starting small scale and multiplier.
This proves Theorem~\ref{thm:map}.

As examples, the map
$(x,y)\mapsto(x,y,x^2,xy,y^2)$
has the stated span at order two
in dimension five at every point.
A graph of $g(x)=x_1^k$ includes
points with zero second derivative
but nonzero $k$th derivative.
These cases are not covered merely
by a full-rank first differential.

\subsection{Necessity for universal smooth-map guarantees}
For a smooth map on an open set to
send every compactly supported
probability satisfying~\eqref{eq:ANC}
to a flattening measure, it is necessary
that at each point some finite jet
satisfy~\eqref{eq:span}. If not, the
ascending linear spans of all derivatives
at that point stabilize in a proper
subspace (their dimensions are bounded);
there is a unit $\theta$ annihilating
them all. Thus
$\theta\cdot(F(x)-F(x_0))$ vanishes
to infinite order at $x_0$.
Choose normalized volume on a small
solid ball centered there within the
domain. It satisfies the original
ball condition: intersection of a
radius-$r$ ball centered in the support
with the support ball has volume
$\gtrsim r^d$ for $r$ sufficiently
small, while intersecting a slab of
relative thickness $t$ has volume
$O(tr^d)$. Its pushforward has
uniformly bounded support and,
after translation by $-F(x_0)$,
mass at least $c_m R^{-d/m}$
in $|\theta\cdot y|\le1/R$ for every
fixed integer $m$, at large $R$.
This follows from Taylor with remainder
$C_m|x-x_0|^m$ and the input ball mass.

We give directly the corresponding
moment obstruction. In frequency use
a product of compactly supported
nonnegative autocorrelation bumps
in the $\theta$ and orthogonal
directions, with normal scale a
small fixed multiple of $R$ and
tangential scales sufficiently
small fixed constants. Its integral
is comparable to $R$, its support
is inside a fixed multiple of $B_R$,
and its inverse transform is
nonnegative everywhere. On the
bounded output support within the
slab it is bounded below by $cR$:
the scaled normal coordinate is
small and tangential coordinates
are bounded, with the scales chosen
to stay inside the neighborhood of
strict positivity of the inverse bumps.
Thus $|\int\widehat\sigma W_R|
\gtrsim R\cdot R^{-d/m}$, and
Hölder for any $p\ge1$ gives
$\int_{B_{CR}}|\widehat\sigma|^p
\gtrsim R^{1-pd/m}$. For each fixed
$p$ take $m>2pd$; no moment satisfies
loss $1/2$. Conversely, if at every
point some finite jet spans, for a
given compact support continuity
makes the finite-spanning condition
open locally, and a finite subcover
chooses one common finite order.
Theorem~\ref{thm:map} proves the
universal guarantee. This necessity
concerns universal input guarantees
on the open set, not a characterization
for a single supported measure.

\section{Unbounded graphs and large affine tilts}
\begin{theorem}\label{thm:global}
Let $g\in C^k(\R^d)$, $k\ge2$, have bounded
derivatives of orders two through $k$ and
uniformly continuous order-$k$ derivatives.
Assume
\begin{equation}\label{eq:uniformjet}
    \inf_{x\in\R^d}\max_{2\le|\alpha|\le k}
                              |\partial^\alpha g(x)|>0 .
\end{equation}
If $\mu$ satisfies~\eqref{eq:ANC}, with
no support bound, the lift by $(x,g(x))$
is flattening.
\end{theorem}
In particular $g=|x|^2$ meets these
hypotheses, proving Theorem~\ref{thm:main}(1).
We first establish two facts to handle
unbounded support without an uncontrolled
number of localized packets.

\subsection{A large-gradient estimate}
Assume the base probability satisfies
unit-ball thin-slab bounds
\begin{equation}\label{eq:globalplate}
 \mu(B(x,1)\cap W(w))\le C w^\theta
                         \quad(0<w\le1)
\end{equation}
for every $x,W$. This follows from
\eqref{eq:small} with $E=0$ by covering
the unit ball with a fixed number of
radius-$r_0$ balls (for $w\ge r_0$
use the mass bound $\mu(\R^d)=1$), with constants
depending on $r_0$.
If $0\le\nu\le\mu$ is supported in
$|\nabla g|\ge L\ge1$ and $g$ has bounded
second derivatives, its lift satisfies
\begin{equation}\label{eq:gradient}
             \int_{B_R}|\widehat{\sigma_\nu}|^2
                                      \lesssim R^{d+1}L^{-\theta}.
\end{equation}
Choose a nonnegative smooth function
$\psi$ of integral one supported in a
sufficiently small ball in $\R^{d+1}$,
so $|\widehat\psi|\ge1/2$ on the unit
ball by the small phase bound. Majorize
the frequency integral by the weight
$4|\widehat\psi(\xi/R)|^2$. Its inverse
transform is supported in $B_{1/R}$
(if the initial support radius is
below $1/2$), with modulus bounded
by $CR^{d+1}$ via the autocorrelation
formula. The resulting positive-pair
integral is bounded by
\[
 C R^{d+1}\iint_{|x-y|\le1,\ |g(x)-g(y)|\le1}
                                               d\nu(x)d\nu(y).
\]
For fixed $x$, Taylor with bounded
second derivatives gives
$|\nabla g(x)\cdot(y-x)|\le C$ on these
pairs, so the $y$ set is a unit-ball
slab of width $C/L$ with unit normal
$\nabla g(x)/|\nabla g(x)|$. Use
\eqref{eq:globalplate} (and the total mass bound for bounded $L$) and integrate
$x$; this proves~\eqref{eq:gradient}.
Since $\|\sigma_\nu\|\le1$, the same
upper bound holds for any higher
moment. Taking $L=R^A$ for
$A>(d+1)/\theta$ makes it bounded.

\subsection{Positive extension of each cube}
Partition $\R^d$ into unit half-open
cubes $Q$, set $Q^+=\{x:\dist(x,\overline Q)<2\}$
and $m_Q=\mu(Q^+)$.
Their overlap is bounded by a
dimensional constant, so
$\sum_Q m_Q\le C_d$. For $m_Q>0$ take
$X$ distributed as $\mu|_{Q^+}/m_Q$
and independent $U$ uniform in the
unit ball. Define a probability
\[
         \nu_Q=\mathcal L(X+\dist(X,\overline Q)U).
\]
There is no displacement inside $Q$,
so $\mu|_Q\le m_Q\nu_Q$. Translated
by the cube center, all these extended
probabilities have support in a
fixed ball. We prove that they
satisfy a common~\eqref{eq:ANC},
including the boundary of $Q^+$.

For an output ball $B(z,r)$ and
a width-$tr$ slab, take
$r\le\min(r_0/8,1/(20c))$ and write
$l=\dist(X,\overline Q)$. If
$l\le\sqrt t\,r$ and an input can
contribute to the tested output set,
it must lie in
$B(z,2r)\cap W(2\sqrt t\,r)$.
If there is positive mass, pick a
support point $x_0$ in this input
set with $\dist(x_0,\overline Q)\le
\sqrt t\,r$ (closed-set limits
would give the same bound by slight
enlargement). Such inputs all lie
in $B(x_0,5r)$, and by~\eqref{eq:ANC}
their original mass is at most
$\varphi(\sqrt t)\mu(B(x_0,5cr))$,
because the relative width is at most
$2\sqrt t/5$. The enlarged ball
$B(x_0,5cr)$ lies entirely in $Q^+$
by the chosen small $r$ and closeness
to the cube. All outputs of these
inputs lie in $B(z,(5+10c)r)$:
their distance from $x_0$ is at
most $5cr$, their displacement is
at most $5cr+\sqrt t\,r$, and
$|x_0-z|\le2r$. Dividing by $m_Q$,
the small-$l$ contribution is
therefore bounded by
$\varphi(\sqrt t)\nu_Q(B(z,(5+10c)r))$.

For $l>\sqrt t\,r$, condition on $X$.
The output is uniform in its ball
of radius $l$. If it meets $B(z,r)$,
its intersection with $B(z,4r)$ has
volume at least $c_d\min(l,r)^d$:
move an intersection point inward
toward the input center by at most
$\min(l,r)$ to place an internal
ball of radius $\min(l,r)/2$.
Its intersection with the original
ball and slab has volume at most
$C_d tr\min(l,r)^{d-1}$ by slicing
orthogonally to the slab, since
either of the two balls bounds the
cross-sectional area. The ratio
is at most $C_d\sqrt t$.
The normalized volume factors
cancel for each conditioning value,
and integrating gives a bound by
$C_d\sqrt t\nu_Q(B(z,4r))$.
Adding both estimates proves
\eqref{eq:ANC} for the family,
with common modulus
$\varphi(\sqrt t)+C_d\sqrt t$,
fixed enlarged factor and common
upper scale. No lower bound on the
mass inside $Q$ or doubling of the
restriction was used.

\subsection{Removing the local affine part}
Let $z_Q$ be the center and
$a_Q=\nabla g(z_Q)$. In centered base
coordinates remove the tangent by
\[
 g_Q(v)=g(z_Q+v)-g(z_Q)-a_Q\cdot v .
\]
On the fixed support ball and its
fixed neighborhood, this family has
uniform first-derivative and value
bounds from the Hessian bound, and
uniform higher derivative bounds
and moduli by hypothesis. Condition
\eqref{eq:uniformjet} remains in
force after removing the affine part.
Translate $\nu_Q$ to the center
and denote its lift by $(v,g_Q(v))$
as $\omega_Q$. Theorem~\ref{thm:map},
with its uniform constants and exponent,
gives for each $\eta>0$ a common even
integer $p=2h\ge2$ such that
$\int_{B_T}|\widehat\omega_Q|^p
\lesssim_\eta T^\eta$.

First sum the original cube lifts
$\lambda_Q$ for which $|a_Q|\le2L$.
By positive domination
$\lambda_Q\le m_Q$ times the image
of $\omega_Q$ under the corresponding
translation and shear
$(v,s)\mapsto(v,s+a_Q\cdot v)$.
Writing this shear as $S$, its transpose sends
$S^{\mathsf T}(\xi,t)=(\xi+t a_Q,t)$ and has determinant one. For $|a_Q|\le2L$ the operator norm is at most $1+2L$, hence $S^{\mathsf T}B_{CR}\subset B_{C'LR}$ for $L\ge1$.
Apply~\eqref{eq:dom} to the $h$th
convolutions and change frequency
under that shear on the fixed
weighted ball, so
$\|\widehat\lambda_Q\|_{L^p(B_R)}
\lesssim_\eta m_Q (C L R)^{\eta/p}$.
Sum by Minkowski using $\sum m_Q\lesssim1$,
also for infinitely many cubes by
monotone exhaustion of the input and
pointwise convergence of its transforms.
On the remaining cubes,
$|\nabla g(x)|\ge L$ for all $x\in Q$
when $L$ is sufficiently large,
by the common Hessian bound.
Their union measure is dominated
by $\mu$ and meets~\eqref{eq:gradient}.
Choose $L=R^A$ as in that estimate
and then $\eta=\epsilon/(1+A)$.
Combining the two parts yields
$\int_{B_R}|\widehat\sigma|^p
\lesssim_\epsilon R^\epsilon$,
with bounded initial scales adjusted
by total mass. This proves
Theorem~\ref{thm:global}.

\subsection{The necessity of uniform control at infinity}
Take instead $g(x)=\sqrt{1+|x|^2}$,
whose Hessian is positive definite
at every point (radial eigenvalue
$(1+|x|^2)^{-3/2}$ and tangential
eigenvalues $(1+|x|^2)^{-1/2}$).
Indeed,
\[
 \nabla g(x)=\frac{x}{\sqrt{1+|x|^2}},\qquad
 D^2g(x)=\frac{I}{\sqrt{1+|x|^2}}
 -\frac{xx^{\mathsf T}}{(1+|x|^2)^{3/2}},
\]
which acts on $x$ and its orthogonal complement with the indicated eigenvalues (at zero all equal one).
Let $T_j=2^{j^2+10}$, $a_j=T_j^3e_1$,
and place mass $2^{-j}$ of normalized
uniform volume on each $B(a_j,1)$,
$j\ge1$. The probability satisfies
the original $c=1$ condition:
for balls centered on support with
$r\le1$, at most one component is met,
intersection volume there is at least
$c_d r^d$ and slab intersection volume
at most $C_d tr^d$, with the common
mass factor cancelling. Its base
density also lies in $L^2$ by disjointness
and square summability of the masses.

Let $\sigma_j$ be the normalized
graph lift of that component.
On its support the error of tangent
approximation is $O(T_j^{-3})$: the segment joining $a_j$ to any support point has length at most one and stays at distance at least $T_j^3-1$ from the origin, so Taylor's integral remainder is bounded by $\frac12\sup\|D^2g\|=O(T_j^{-3})$. For
$|t|\le cT_j$ and $|\xi+t\nabla g(a_j)|\le c$,
the phase differences from the phase
at $a_j$ are uniformly small, for
fixed sufficiently small $c$. Thus
$|\widehat{\sigma_j}(\xi,t)|\ge1/2$
throughout this region, which has
volume $\asymp T_j$ and fits in $B_{T_j}$
since $|\nabla g|\le1$.
The full lift positively dominates
$2^{-j}\sigma_j$, so for each integer
$h\ge1$, use~\eqref{eq:dom} and
$\sigma^{*h}\ge2^{-jh}\sigma_j^{*h}$
on a weighted ball centered at zero.
Its support is within $B_{CT_j}$ and
its weight is bounded, giving
$\int_{B_{CT_j}}|\widehat\sigma|^{2h}
\gtrsim_h 2^{-2jh}T_j$.
Since $\log T_j\asymp j^2$, this grows
as $T_j^{1-o(1)}$ for every fixed $h$.
All finite positive moments fail by
$|\widehat\sigma|\le1$ and taking a
larger even exponent. This example
violates~\eqref{eq:uniformjet};
no conclusion for an arbitrary
unbounded pointwise curved graph
can be drawn from Theorem~\ref{thm:global}.

\section{Weak projection flattening is not enough}
We now prove the counterexample of
Theorem~\ref{thm:main}(2) in a transferable form.
Let $V\subset\R^d$ be open and $g$ smooth
real-valued on $V$. Put $e(t)=e^{2\pi it}$.
Suppose that for some $s>0$ and each
$0<\alpha<s$, $a\in C_c^\infty(V)$,
\begin{equation}\label{eq:phaseinput}
 \sup_\xi (1+|\xi|)^\alpha
         |\widehat{a e(\lambda g)}(\xi)|
                  \le C_{a,\alpha}|\lambda|^{\alpha-s}
                              \qquad (|\lambda|\ge1).
\end{equation}
Then for every fixed such $\alpha$ and
each nonempty open subset of $V$ there
is a compactly supported probability
$\mu$ in that subset with
\begin{equation}\label{eq:counter}
 \begin{gathered}
 |\widehat\mu(\xi)|\le C(1+|\xi|)^{-\alpha},\\
 \limsup_{R\to\infty}
 \frac{\log\int_{B_R}|\widehat\sigma|^p}{\log R}
                           \ge\min(s-\alpha,1)
                 \qquad(0<p<\infty),\qquad
                 \sigma=(x,g(x))_*\mu .
 \end{gathered}
\end{equation}
The same $\mu$ has both properties for all
finite $p$ and its projection Fourier
transform belongs to $L^p(\R^d)$ for
$p>d/\alpha$. It follows that positive
Fourier decay in the base is insufficient
for flattening on the graph.

\subsection{Construction by positive periodic weights}
Take an initial nonnegative $a_0\in C_c^\infty$
probability density in the chosen open
subset. Let $\Delta=s-\alpha>0$.
Choose strictly increasing numbers
$0<\beta_j<\min(\Delta,1)$ tending to
$\min(\Delta,1)$, and put
$\delta_j=\beta_j/(1-\beta_j)$.
At the $j$th step choose a large positive
integer $N_j$ (strictly increasing) after
all preceding factors have been fixed,
and set $M_j=N_j^{\delta_j}$.
For a fixed nonnegative $\chi\in C_c^\infty
((-1/100,1/100))$ with integral one,
write the positive periodic function
\[
 b_M(t)=\sum_{l\in\Z} M\chi(M(t-l)),\qquad
                  a_j(x)=a_{j-1}(x)b_{M_j}(N_jg(x)).
\]
The Fourier coefficient at integer $k$
of this one-periodic bump is
$\widehat\chi(k/M)$, by integrating
over one period and substituting into
the sum. In particular the constant
coefficient is one. The functions
$a_j$ are smooth, nonnegative and
supported within the original fixed
compact set.
Using the rapidly decaying coefficients,
absolute convergence of their Fourier
series, and~\eqref{eq:phaseinput} for
the already fixed $a_{j-1}$ gives
\begin{equation}\label{eq:increment}
 \begin{aligned}
 \sup_\xi(1+|\xi|)^\alpha
             |\widehat{a_j-a_{j-1}}(\xi)|
 &\le C_{a_{j-1},\alpha}N_j^{-\Delta}
         \sum_{k\ne0}(1+|k|/M_j)^{-3}|k|^{-\Delta}\\
 &\le C'_{a_{j-1},\alpha}N_j^{-\Delta}
        (1+\log M_j)M_j^{\max(1-\Delta,0)} .
 \end{aligned}
\end{equation}
For the sum split $|k|\le M_j$ where
the standard power sums give a constant,
logarithm, or $M_j^{1-\Delta}$, and
on the tail use the extra third power.
If $\Delta<1$, the exponent of $N_j$
in the last expression is
$-\Delta+\delta_j(1-\Delta)<0$
because $\beta_j<\Delta$. If $\Delta\ge1$,
it is just $-\Delta<0$.
Thus at each step choose $N_j$ sufficiently
large for the entire upper bound to be
at most $2^{-j-3}$. The dependence on
the preceding smooth amplitude is
permissible, as it has already been fixed;
there is no need for uniform derivative
bounds across all $j$.

At zero frequency this ensures total
masses between $7/8$ and $9/8$ (the
geometric error sum is $1/8$).
Taking a weakly convergent subsequence
on the common compact support, then
normalizing its limiting mass gives a probability $\mu$. In fact for each fixed $\xi$, the bounded continuous function $e^{-2\pi i x\cdot\xi}$ on the common compact support gives convergence of the Fourier transforms along the subsequence. The total mass converges at $\xi=0$ to a number in $[7/8,9/8]$, so normalization is legitimate. Since the weighted
Fourier increments are summable and
$a_0$ rapidly decays in frequency,
the resulting transform satisfies the
first inequality of~\eqref{eq:counter}.
For every fixed $j$, all later support
sets are contained in the closed set
\[
                 \dist(N_jg(x),\Z)\le(100M_j)^{-1},
\]
since the new multiplier vanishes
elsewhere and later multipliers preserve
this constraint. By the support property
of weak limits, $\mu$ is supported there
for every $j$. Therefore for integers
$1\le m\le\lfloor M_j\rfloor$,
$\Rea\widehat\sigma(0,mN_j)\ge
\cos(2\pi/100)>1/2$. The graph image
is compact, which makes the Fourier
transform Lipschitz: for any frequencies
the difference is bounded by
$2\pi\sup_{\operatorname{supp}\sigma}|x|$
times their separation.
The indicated values therefore have
uniformly positive modulus, at least
$1/2$, on balls of a fixed positive
radius about them. These balls can
be chosen disjoint because $N_j\to\infty$,
and lie in $B_{R_j}$ for $R_j=2N_j M_j$
at large $j$. Thus their contribution
to every fixed $p>0$ is at least
$c_p M_j$ with a constant independent
of $j$. Since
$\log M_j/\log(R_j/2)=\beta_j$,
the second line of~\eqref{eq:counter}
follows. The positive-volume neighborhoods
are necessary here; merely obtaining
large values on a countable set would
not yield moment growth.

\subsection{Verifying the oscillatory input}
For $g(x)=|x|^2$,~\eqref{eq:phaseinput}
holds with $s=d/2$. First for any
compact smooth amplitude,
\begin{equation}\label{eq:fresnel}
 \left|\widehat{a e(\lambda|\cdot|^2)}(\xi)\right|
                      \le (2|\lambda|)^{-d/2}\|\widehat a\|_1 .
\end{equation}
For a proof damp the oscillatory factor
by $e^{-\pi h|x|^2}$, $h>0$.
Its Fourier transform is
$(h-2i\lambda)^{-d/2}
\exp(-\pi|\xi|^2/(h-2i\lambda))$
by Gaussian integration (the complex
Gaussian identity follows by analytic
continuation from positive real Gaussian parameters in the right half-plane, with the branch real on positive real arguments). Since $\Rea((h-2i\lambda)^{-1})=h/(h^2+4\lambda^2)>0$, the exponential has modulus
at most one and the prefactor has modulus
at most $(2|\lambda|)^{-d/2}$.
Multiplying by $a$ convolves with
$\widehat a$ so the same bound with
$\|\widehat a\|_1$ holds. Let $h\downarrow0$
using dominated convergence on the
compact real support.
On $|\xi|\le C_a|\lambda|$ this
immediately implies the required
weighted inequality with exponent
$\alpha-d/2$.
For $|\xi|>C_a|\lambda|$, choose $C_a$
larger than $4(1+\sup|x|)$ on the
amplitude support. The derivative of
the full phase in direction $\xi/|\xi|$
then has modulus at least $|\xi|/2$;
its second derivative is $O(|\xi|)$
and higher ones zero. Repeated integration
by parts with the reciprocal directional
derivative yields $O_{a,m}(|\xi|^{-m})$:
each derivative of the normalized
reciprocal is bounded by a constant
times $|\xi|^{-1}$, and derivatives of
$a$ remain compactly supported.
Take $m>d/2+\alpha$, giving the same
weighted bound on this far region.

The identical argument for a real
quadratic form of rank $l\ge1$ gives
$s=l/2$. Diagonalize orthogonally; in
each nonzero quadratic coordinate use
the Gaussian factor with its nonzero
eigenvalue, and in the remaining
directions integrate the compact
amplitude directly. The resulting
undamped bound is $C_a|\lambda|^{-l/2}$;
the same far-direction integration
by parts works, since the phase
derivative is dominated by the
large frequency beyond a fixed
multiple of $|\lambda|$.
An affine addition to the height
only translates the frequency by
a vector of order $|\lambda|$,
which is absorbed by the near-region
threshold. For instance the
cylindrical graph $g=x_1^2$ also
admits positive-decay counterexamples.

For the paraboloid choose $0<\alpha<d/2$
in~\eqref{eq:counter} to obtain
Theorem~\ref{thm:main}(2).
Given $p_0>2$ choose
$d/p_0<\alpha<d/2$; then the
Fourier pointwise decay implies
global $L^{p_0}$ integrability by
radial integration, so the base
has property~\eqref{eq:flatten}.
The counterexample is atomless and
not supported in any affine hyperplane:
indeed along any nonzero line of
frequencies the Fourier transform
tends to zero. For clarity this
implies that every one-dimensional
projection has no atoms, by integrating
the squared transform against a
normalized expanding Gaussian frequency
weight: dominated convergence at
nonzero rescaled frequencies makes
the integral tend to zero, while the
nonnegative spatial Gaussian kernel
has contribution from the diagonal
equal to the sum of squared atomic
masses in the projection. Thus no
projection atom is possible. In
particular a base atom or a
hyperplane-supported base is
excluded. No claim is made that
the exponent in~\eqref{eq:counter}
is the optimal growth exponent at
a fixed decay rate for every input.

\section{The full-dimensional second-moment endpoint}
Assume now that $\mu$ is any base probability
such that for all $\eta>0$,
\begin{equation}\label{eq:full}
                \int_{B_T}|\widehat\mu|^2
                               \le C_\eta T^\eta\quad(T\ge1).
\end{equation}
For example $\widehat\mu\in L^2$ gives
this, and the pointwise decay bounds
$|\widehat\mu(\xi)|\lesssim_\eta
(1+|\xi|)^{-d/2+\eta}$ for each $\eta>0$
give it by radial integration with
a smaller chosen exponent. We prove
the fixed output moment
$q=2+4/d$ of Theorem~\ref{thm:main}(3)
without affine-non-concentration
or any support-size assumption.

\subsection{The far base part}
Choose a nonnegative compact smooth
probability density $\chi$ supported
in the unit ball; write
$\chi_h(x)=h^{-d}\chi(x/h)$.
Plancherel and~\eqref{eq:full} imply
\begin{equation}\label{eq:smooth}
                      \|\chi_h*\mu\|_2^2\lesssim_\eta h^{-\eta}
                                                \quad(0<h<1).
\end{equation}
Indeed split the Fourier integral at
radius $1/h$ and then into growing
dyadic annuli. In each apply
\eqref{eq:full} at its outer radius,
and multiply by the arbitrarily rapid
decay of $\widehat\chi(h\xi)$ there;
choose its decay exponent larger than
$\eta$ and sum geometrically.
For the portion of a width-$h$ slab
inside a unit ball, the $h$-neighborhood
of that portion has volume at most
$C_d h$ by perpendicular slicing.
The convolved probability assigns at
least the original portion's mass
to that neighborhood, since the
smoothing kernel has support radius
$h$. Cauchy--Schwarz and~\eqref{eq:smooth}
with $\eta=1/2$ bound its mass by
$C h^{1/4}$. Thus~\eqref{eq:globalplate}
holds with $\theta=1/4$.
Take $A=4(d+2)$ and $L=R^A$,
and choose $0\le a\le1$ smooth
compact cutoff identically one on
$B_1$, $a_L(x)=a(x/L)$.
The far input $(1-a_L)\mu$
lives where $|x|\ge L$,
so $|\nabla|x|^2|\ge2L$.
Its graph transform has bounded
$q$th integral over $B_R$ by
\eqref{eq:gradient}.
It remains only to estimate the
lift of $a_L\mu$.

\subsection{A finite-time critical estimate}
For $f\in L^2(\R^d)$ define
\[
 Tf(\xi,t)=\int e^{-2\pi i(x\cdot\xi+t|x|^2)}
                                      a_L(x)f(x)dx,\qquad |t|\le R.
\]
We claim
\begin{equation}\label{eq:TT}
 \|Tf\|_{L^q(\R^d\times[-R,R])}
       \le C_d(1+\log(2+RL^2))^{1/q}\|f\|_2,
                             \qquad q=2+4/d.
\end{equation}
To verify this, start with compact smooth
test functions in the adjoint, using
Fubini for integration over bounded
time and the smooth compact frequency
input $a_L$. The operator $TT^*$ at
time difference $s=t-t'$ is spatial
convolution with the Fourier transform
of $a_L(x)^2e^{-2\pi i s |x|^2}$.
Its $L^2\to L^2$ operator norm is
at most one by Plancherel and $|a_L|\le1$.
Its $L^1\to L^\infty$ norm is at most
$C\min(L^d,|s|^{-d/2})$:
the first bound is direct absolute
integration of the cutoff; the
second is~\eqref{eq:fresnel} since
$\|\widehat{a_L^2}\|_1$ is
independent of scale by substitution.
Interpolate the spatial operator to
$L^{q'}\to L^q$ by the Riesz--Thorin
theorem with parameter $1-2/q$.
The resulting norm is bounded by
\[
                      C\min(L^{4/q},|s|^{-2/q}),
\]
as $d(1-2/q)=4/q$.
Its time kernel truncated to
$[-2R,2R]$ has $L^{q/2}$ norm
at most $C(1+\log(2+RL^2))^{2/q}$:
raise it to $q/2$ to integrate
$\min(L^2,|s|^{-1})$ and split at
$|s|=L^{-2}$. Young's inequality
in time maps $L^{q'}$ to $L^q$
with that norm
($1/q'=1-1/q$ and $1+1/q=1/q'+2/q$).
Minkowski in the spatial step
and this time estimate give the
$TT^*$ bound. Taking the square
root by Hilbert-space duality
($\|T^*g\|_2^2=\langle TT^*g,g\rangle$
and Hölder) proves~\eqref{eq:TT}
and the bounded extension to all $f$.

\subsection{Approximating the measure by a density}
Let $h=(10RL)^{-2}$ and
$f=\chi_h*\mu$. For $|(\xi,t)|\le R$,
the phase-cutoff function
$a_L(x)e^{-2\pi i(x\cdot\xi+t|x|^2)}$
has global Lipschitz constant at
most $CRL$: on the cutoff support
the phase gradient has order $RL$,
the cutoff derivative is $O(1/L)$
and outside the support both
are zero as needed for the product.
Convolution by $\chi_h$ therefore
changes its integral against $\mu$
by at most $CRLh=O((RL)^{-1})$,
using the support radius and total
mass. The $q$th error integral on
$B_R$ is at most
$C R^{d+1}(RL)^{-q}$, bounded by
the chosen large power $A$.
For the main term use
\eqref{eq:TT} and~\eqref{eq:smooth}:
\[
 \int_{B_R}|Tf|^q
                   \lesssim_\eta (1+\log(2+RL^2))(10RL)^{\eta q}.
\]
For any fixed $\epsilon>0$, choose
$\eta=\epsilon/(2q(1+A))$;
the remaining logarithm $1+\log(2+R^{2A+1})$ is $O_{A,\epsilon}(R^{\epsilon/2})$ for $R\ge1$, by the elementary bound $\log R\le 2 R^{\epsilon/2}/\epsilon$.
Together with the far part and
bounded smoothing error this proves
the $q$th moment bound
$C'_\epsilon R^\epsilon$.
The input exponent two is the
precise universal threshold when
only one projection moment is
assumed: it suffices here, while
Section 6 showed failure for any
fixed higher-order moment even
when the stronger global norm is
finite. Lower-order projection
moments imply the second-moment
hypothesis for a probability,
since its transform has modulus
at most one. These are uniform
implications, not necessity for
each individual lifting example.

\subsection{Sharpness of the output exponent}
Take the compactly supported
probability with Lebesgue density
\[
 f(x)=c_d |x|^{-d/2} (\log(2/|x|))^{-1}
                                      1_{\{0<|x|<1/2\}},
\]
where $c_d$ normalizes its integral.
It belongs to $L^2$:
in radial coordinates the squared
integral near zero is a multiple
of $\int_0^{1/2}dr/(r(\log(2/r))^2)$,
which is finite by a logarithmic
substitution. For large $R$,
\[
      \mu(B(0,cR^{-1/2}))\gtrsim_c R^{-d/4}/\log R,
\]
as seen by integrating just over
the outer half-radius annulus.
Choose a nonnegative smooth
$\Phi$ compactly supported in
the half-unit ball of $\R^{d+1}$,
with nonnegative inverse Fourier
transform positive near zero
(by an autocorrelation as before).
Put $\Phi_R(\xi,t)=\Phi(\xi/\sqrt R,t/R)$,
$V_R=R^{d/2+1}$. Its support lies
in $B_R$ and its inverse transform
is $V_R\check\Phi(\sqrt R x,R y)$.
On the graph with $|x|\le cR^{-1/2}$
both $\sqrt R x$ and $R y=R|x|^2$
are sufficiently small when $c$
is fixed small. The inverse
weight is at least $c'V_R$ there
and nonnegative everywhere.
For any $1\le p<\infty$, integrate
against the positive lift and apply
Hölder to the frequency representation:
\[
 c' V_R\mu(B(0,cR^{-1/2}))\le
 \left|\int\widehat\sigma\Phi_R\right|
                   \le C_p V_R^{1-1/p}
                              \|\widehat\sigma\|_{L^p(B_R)} .
\]
Raise to $p$ and insert the ball
mass bound. We obtain
\[
 \int_{B_R}|\widehat\sigma|^p
                 \gtrsim_p R^{d/2+1-pd/4}(\log R)^{-p}.
\]
Every $p<2+4/d$, $p\ge1$, gives
fixed positive power growth; for
$0<p<1$ the $p=1$ lower bound
applies because the transform is
bounded by one. The projection
satisfies~\eqref{eq:full} by
Plancherel and its $L^2$ density.
This shows no smaller fixed
output exponent can replace
$q=2+4/d$ universally and completes
Theorem~\ref{thm:main}.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning,
literature examination, editing and LaTeX typesetting.
The authors take full responsibility for the content of this paper.

\par\noindent\textit{Lean 4 formalization.} The numbered results are formalized in Lean 4; the source and verification information are available at \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/b2838fc07bc042e9998dd79912540f3a006fe235/when-projection-flattening-lifts-to-paraboloids}{the fixed paper-specific repository commit.}

\end{document}